\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,color}
\definecolor{ink}{rgb}{.08,.26,.33}
\usepackage[colorlinks=true,allcolors=ink,pdftitle={Universal tails of independence polynomials of subcubic trees}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\al}{\alpha}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Universal tails of independence polynomials\\[3pt] of subcubic trees\par}
\medskip
{\normalsize Submitted by Lukas Koebis\par}
\smallskip
{\small 16 December 2026}
\end{center}
\begin{abstract}
We prescribe the signs of log-concavity at the last $k$ interior indices of the independence polynomial of a tree of maximum degree at most three. Each inequality can have its own multiplicative margin. For $k$ consecutive terminal failures by a factor exceeding $B\ge1$, the minimum number of vertices is $\Theta(k\log(k+2)+k^3\log B)$, even allowing arbitrary trees. We attain this order both with a unique maximum independent set and, separately, with a perfect matching. The construction also approximates any polynomial with nonnegative coefficients and constant term one by normalized and rescaled reciprocal independence polynomials, locally uniformly on the complex plane.
\end{abstract}

\section{Statements}
For a finite simple tree $T$ write $I_T(z)=\sum_{i=0}^{\al}a_i z^i$ for its independence polynomial. Thus $a_i$ counts independent sets of size $i$ and $\al=\al(T)$ is the largest such size. Define its reversed polynomial and the sign test at distance $j$ from the top by
\[
 P_T(u)=u^\al I_T(1/u)=\sum_{j=0}^\al c_j u^j,\qquad
 D_j=c_j^2-c_{j-1}c_{j+1},\quad 1\le j<\al .
\]
Here $c_j=a_{\al-j}$. A negative $D_j$ is a failure of log-concavity at $\al-j$. A tree is subcubic if its maximum degree is at most three.

\begin{theorem}\label{signs}
Let $d=k+1\ge2$, $B_1,\ldots,B_k\ge1$ and $\sigma_1,\ldots,\sigma_k\in\{-1,1\}$. Put $\Lambda=\sum_{i=1}^k \min(i,d-i)\log B_i$. There is a subcubic tree with a unique maximum independent set such that
\[
 \left(\frac{c_j^2}{c_{j-1}c_{j+1}}\right)^{\sigma_j}> B_j\quad(1\le j\le k),\qquad
 2\al-|V(T)|=d,
\]
of order $O(d\log d+d\Lambda)$. For $\sigma_1=\cdots=\sigma_k=-1$, the minimum order among all trees is $\Theta(d\log d+d\Lambda)$. All constants are absolute.
\end{theorem}

\begin{theorem}\label{univ}
Let $p(x)=1+\sum_{j=1}^d p_j x^j$ with $d\ge1$ and all $p_j>0$. For every sufficiently large integer $L$ there is a subcubic tree $T_L$ with a unique maximum independent set, $2\al(T_L)-|V(T_L)|=d$, and $O_p(\log L)$ vertices such that
\[
 P_{T_L}(x/L^2)\ \longrightarrow\ p(x)
\]
uniformly on every compact subset of the complex plane. On the closed unit disk the error is $O_p((\log L)/L)$.
\end{theorem}

\newpage
\section{Context and the first lower bound}

Galvin~\cite{galvin} studied how far log-concavity failures can occur below the top after the counterexamples of Kadrawi and Levit~\cite{kl}. Bautista-Ramos~\cite{br} established arbitrarily many failures in a single tree, and later obtained unboundedly many for spherically symmetric trees of maximum degree at most three~\cite{br2}. Bautista-Ramos, Guill\'en-Galv\'an and G\'omez-Salgado~\cite{bgg} exhibited consecutive failures and raised the possibility of arbitrarily long runs. Unrestricted consecutive runs have since been reported by Yu~\cite{yu} and by the TrureTuring project~\cite{tt}. Fan~\cite{fan} constructed trees with perfect matchings having simultaneous failures at alternating positions near the top.

Our results concern arbitrary \emph{strict signs}, including the intervening successes, in a terminal interval. They impose a bound of three on the maximum degree, obtain the optimal order of growth for a terminal run of failures, and prescribe the scaled coefficients themselves. Section~\ref{pm} gives a construction with a perfect matching. For the $t$ odd distances in Fan~\cite{fan} the order drops from $O(t^3)$ to $O(t\log(t+2))$, with a free choice of the intervening signs. We do not address whether the unscaled coefficients of every tree are unimodal. Indeed for a fixed positive target in Theorem~\ref{univ}, $c_j/c_{j-1}\sim L^2 p_j/p_{j-1}$ for $1\le j\le d$, with $p_0=1$.

Taking $B_j=1$ prescribes the strict signs of $D_j$. For $B_j=B\ge1$ constant across the indices, $\Lambda=\lfloor d^2/4\rfloor\log B$, giving the sharp order $\Theta(k\log(k+2)+k^3\log B)$ for consecutive terminal failures.

\paragraph{Why a long terminal run needs many vertices.}
Let $n=|V(T)|$. Each independent set of size $\al-1$ extends to a maximum one in at most two ways. Any two allowable extension vertices must be adjacent, and a tree has no triangle. Counting the results of deleting one vertex from a maximum set, and using bipartiteness, gives
\[
 2c_1\ge \al c_0,\qquad \frac{c_1}{c_0}\ge \frac{n}{4}.
\]
If $D_1,\ldots,D_k<0$, the successive ratios $c_j/c_{j-1}$ strictly increase through $j=k+1$. Hence
\[
 2^n\ge c_{k+1}\ge c_0(n/4)^{k+1}.
\]
Since $n\ge k+1$, this gives $n=\Omega(k\log(k+2))$. The same argument holds for any triangle-free graph with independence number at least half its order.

\paragraph{Outline of the construction.}
Each stage will append a new highest-degree term to a limiting polynomial. With $p_0=1$, set $b_j=p_j/p_{j-1}$. The ideal operation on two polynomials is
\begin{equation}\label{ideal}
 (U,V)\longmapsto(U+V,b_j xV).
\end{equation}
Starting at $(0,1)$, the sum of the two entries after $d$ steps is exactly $p(x)$. In a tree one can track independent sets that include or exclude a specified root. We build rooted trees that approximate \eqref{ideal} in those two states. To treat growing $d$, we bound errors for the full product of the operations.

\newpage
\section{A sharp lower bound for failures with a margin}\label{sep}
Suppose $c_{j-1}c_{j+1}>B_j c_j^2$ for $1\le j<d=k+1$. We can take $d\ge6$, since $B_j<2^{2n}$ is enough for bounded $d$. Put $f(i)=\log(c_i/c_0)$, and let
\[
 G(i,j)=\frac{\min(i,j)(d-\max(i,j))}{d}\qquad(0\le i,j\le d).
\]
This function vanishes at $i=0,d$ and $2G(i,j)-G(i-1,j)-G(i+1,j)=\mathbf 1_{i=j}$ for $1\le i,j<d$, by its two linear pieces. Thus $f(i)+\sum_{j=1}^{d-1}G(i,j)\log B_j$ is convex. Comparing with its endpoint chord gives
\begin{equation}\label{chord}
 f(i)\le \frac{i}{d} f(d)-\sum_{j=1}^{d-1} G(i,j)\log B_j .
\end{equation}

We relate $c_0c_d$ to two intermediate coefficients by exchanging parts of independent sets. Fix an ordering of the vertices and, at each vertex, an ordering of its incident edges. Given an ordered pair of independent sets $X,Y$ of sizes $\al,\al-d$, give each vertex signed weight $\mathbf 1_X-\mathbf 1_Y$, of total weight $d$. There is a vertex $v$ such that every component of $T-v$ has weight at most $2d/3$. Indeed orient an edge towards a side of weight greater than $2d/3$ if such a side exists. Both sides cannot qualify, so this partial orientation of a tree has a sink.

Choose a union $S$ of components of $T-v$ with weight $t\in[d/3,2d/3]$. If a single component qualifies, take it. Otherwise all components weigh less than $d/3$, and their total is at least $d-1$. Take the shortest prefix of the component order induced by the incident edges with weight at least $d/3$. The final increment is less than $d/3$, even though some earlier increments may be negative. All choices can be made deterministic.

Exchange $X,Y$ on $S$ and remove $v$ from both. This leaves two independent sets since all edges from $S$ to its complement meet $v$. Their deficits from $\al$ are
\[
 j=t+\mathbf 1_X(v),\qquad \ell=d-t+\mathbf 1_Y(v).
\]
Thus $d/3\le j,\ell\le5d/6$ and $j+\ell\le d+2$. Given $v$, the choice of single component or prefix with its index, and the old memberships of $v$, the exchange can be inverted. There are at most $8n^2$ such records, each determining at most $d+1$ possible deficit pairs since the sum is known. Hence for some such $j,\ell$,
\[
 c_0c_d\le 8n^2(d+1)c_j c_\ell .
\]
For $d/3\le i\le5d/6$ we have $G(i,r)\ge\min(r,d-r)/6$. Taking logarithms and applying \eqref{chord} to both indices gives
\[
 \frac{\Lambda}{3}\le \frac{2}{d} f(d)+O(\log n)=O(n/d).
\]
Here $0\le f(d)\le n\log 2$, by increasing ratios and $n\ge6$, and $d\log n=O(n)$ by Section~2. This gives $n=\Omega(d\Lambda)$, as required.

\newpage
\section{Encoding an integer with logarithmically many vertices}
For a rooted tree write $A(z)$ and $B(z)$ for the parts of the independence polynomial counting sets containing and omitting the root, respectively. Making a new root above children with pairs $(A_i,B_i)$ gives
\begin{equation}\label{rec}
 A=z\prod_i B_i,\qquad B=\prod_i(A_i+B_i).
\end{equation}
All new roots below have at most two children. A nonroot has at most one additional edge, to its parent.

For every integer $N\ge1$ construct a rooted tree $G_N$. It has $2g-1$ vertices for some $g$, and we will write the pair as
\[
 A=z^g a(u),\qquad B=z^{g-1}b(u),\qquad u=1/z .
\]
Start with a single vertex, so $g=1$ and $(a,b)=(1,1)$. There are two operations. In both, place two new vertices above the root in a chain, making the last vertex the new root. In the second operation also give that new root a second child, an endpoint of a new two-vertex path. By \eqref{rec}, the normalized updates are
\begin{align}
 (a,b)&\longmapsto \big(a+ub,\ a+(1+u)b\big), \label{one}\\
 (a,b)&\longmapsto \big((1+u)(a+ub),\ (2+u)(a+(1+u)b)\big).\label{two}
\end{align}
Here $g$ increases by one or two respectively. In \eqref{two} the extra path contributes $1+z$ when the root is included and $1+2z$ when it is omitted.

Thus $a,b$ are nonnegative-coefficient polynomials with $a(0)=1$. The integer $b(0)$ changes from $m$ to $m+1$ or $2m+2$. To obtain $N$, work backwards, stopping at one, reducing an odd value greater than one or the value two by one, and replacing any even value at least four by its half minus one. Until the value is at most three, at least one halving occurs every two steps. This gives $b(0)=N$ in $O(\log(N+2))$ steps. In particular $G_N$ has independence number $g$ and a unique maximum independent set.

\begin{lemma}\label{tune}
For $N\le C L$, where $C$ is fixed, and fixed $R>0$, uniformly on $|u|\le R/L^2$,
\[
 a(u)=1+O_{C,R}((\log L)/L),\qquad
 b(u)=N+O_{C,R}(\log L).
\]
\end{lemma}
\begin{proof}
By positivity it suffices to bound the increments above the constant terms at $u=R/L^2$. Suppose at the current stage $a(u)\le H$ and $b(u)\le mH$ with $m=b(0)$. Initially $H=1$. In \eqref{one}, the two new entries are bounded by $(1+um)H$ and $(m+1)(1+um)H$, respectively. In \eqref{two} these bounds acquire factors of $1+u$ and $2+u$, respectively. Hence for either update we can take $H'=(1+u)(1+um)H$ with the new $m'$. Since $m\le N$, the accumulated factor is at most $\exp(O_{C,R}((\log L)/L))$. Subtracting the constant terms gives both claims.
\end{proof}
\newpage
\section{Implementing the two-state operation}
Let $Q$ be the previously constructed rooted tree and let $\al$ be its independence number. Write
\[
 (A_Q,B_Q)=z^\al(U(u),V(u)).
\]
Initially $Q$ is empty, with $\al=0$ and $(U,V)=(0,1)$. Take two copies of $G_N$ from the preceding section. Make $D$ a new parent of the first copy, and $W$ a new parent of the second copy and $Q$ (omitting $Q$ when it is empty). Give $D,W$ a common new parent as the root of $Q'$.

Put $t=a+ub$. The pair at $D$ is $z^g(b,t)$. The pair at $W$ is $z^{g+\al}(bV,t(U+V))$. Applying \eqref{rec} at the new root and dividing both entries by $z^{\al+2g+1}$ gives the exact relation
\begin{equation}\label{matrix}
 \begin{pmatrix} U'\\ V'\end{pmatrix}
 =
 \underbrace{\begin{pmatrix}
 t^2 & t^2\\
 u(t+b)t & u(t+b)^2
 \end{pmatrix}}_{M_N(u)}
 \begin{pmatrix} U\\ V\end{pmatrix}.
\end{equation}
In particular, if $U(0)+V(0)=1$, the new constant terms are $(1,0)$. There are no negative powers of $u$. Thus $\al(Q')=\al+2g+1$ and $Q'$ has a unique maximum independent set. Since $4g+1$ vertices were added, $2\al-|V|$ increases by exactly one.

For a positive real $b_*$ choose $N=\max(1,\lfloor L\sqrt{b_*}\rfloor)$. On every fixed disk $|x|\le R$, Lemma~\ref{tune} gives
\[
 t(x/L^2)=1+O((\log L)/L),\qquad
 \frac{(t+b)(x/L^2)}{L}=\sqrt{b_*}+O((\log L)/L).
\]
In particular
\begin{equation}\label{error}
 M_N(x/L^2)=
 \begin{pmatrix}1&1\\0&b_*x\end{pmatrix}
 + O((\log L)/L)
\end{equation}
entrywise, uniformly for $b_*$ in any fixed bounded positive range. The ideal matrix is precisely \eqref{ideal}.

\begin{proof}[Proof of Theorem~\ref{univ}]
Apply \eqref{matrix} successively with $N_j=\max(1,\lfloor L\sqrt{p_j/p_{j-1}}\rfloor)$, $1\le j\le d$, using $p_0=1$. On each fixed disk the product of this fixed number of matrices converges to their ideal product by \eqref{error}, with error $O_{p,R}((\log L)/L)$. The ideal column after $j$ steps is
\[
 \left(\sum_{i=0}^{j-1}p_i x^i,\ p_j x^j\right)^{\!{\rm T}}.
\]
Adding its entries and using the order, degree and constant-term calculations proves the theorem.
\end{proof}

\paragraph{An explicit example.}
Use four steps of \eqref{matrix} with $N=55,124,279,624$ in order. Starting from the single vertex in each $G_N$ and applying \eqref{one}--\eqref{two} as prescribed gives $256$ vertices in total and $\al=130$. Keeping terms through $u^4$ gives
\[
 (c_0,c_1,c_2,c_3,c_4)=(1,10124,208110978,8622168338204,1517859588973210097).
\]
Thus $c_{j-1}c_{j+1}>2c_j^2$ at all three indices $j=1,2,3$.

\newpage
\section{Arbitrary signs in the optimal order of growth}

\begin{proof}[Proof of Theorem~\ref{signs}]
Put $q_i=B_i(1+d^{-2})$, $h=\exp(\Lambda+1)$ and $L=\lceil d^8 h^{12}\rceil$. With the kernel of Section~\ref{sep}, take
\[
 p_j=\exp\left(\sum_{i=1}^{d-1}G(j,i)\sigma_i\log q_i\right),\qquad b_j=p_j/p_{j-1}\ (j\ge1).
\]
Then $p_0=p_d=1$ and $(p_j^2/(p_{j-1}p_{j+1}))^{\sigma_j}=q_j$ for $1\le j<d$. Since $0\le G(j,i)\le\min(i,d-i)$ and $\sum_i\min(i,d-i)\log(1+d^{-2})\le1$, we have $h^{-1}\le p_j\le h$. Thus every consecutive product of the $b_j$ lies in $[h^{-2},h^2]$.

We need estimates uniform in $h$ on $|x|\le1$, as $d+h\to\infty$. For $N\le Lh$ the proof of Lemma~\ref{tune} bounds the accumulated factor by $\exp(O(h\log L/L))$, since $\log(N+2)=O(\log L)$. Thus for $b_*=b_j$, with $u=x/L^2$ and the same rounded $N$ as in \eqref{error},
\[
 t=1+O(h\log L/L),\qquad (t+b)/L=\sqrt{b_*}+O(h^2\log L/L).
\]
Rounding contributes at most $1/L$ to the second error. Hence \eqref{matrix} differs from the ideal matrix by at most $\epsilon=C h^3\log L/L$ in maximum absolute row sum norm, with $C$ absolute. Indeed the bottom right entry involves the square of a quantity of order at most $h$, and the bottom left is $O(h/L)$.

Any product of consecutive ideal matrices has norm at most $2dh^2$, since each entry is a sum of at most $d$ terms of modulus at most $h^2$. Expanding the product by positions of the error matrices bounds the difference between exact and ideal products by
\[
 \sum_{\ell=1}^d\binom d\ell (2dh^2)^{\ell+1}\epsilon^\ell
 \le 2dh^2\big(\exp(2d^2 h^2\epsilon)-1\big)
 =O(d^3 h^4\epsilon)=o(d^{-2}/h).
\]
Indeed $d^5 h^5\epsilon=O(d^{-3} h^{-4}(\log d+\log h))=o(1)$. Applying to $(0,1)^{\rm T}$ and summing the entries costs at most a factor of two. Cauchy's estimate and $p_j\ge1/h$ now give uniformly for $0\le j\le d$,
\[
 c_j L^{-2j}=p_j\big(1+o(d^{-2})\big).
\]
The scaling cancels from the ratios. Their signed powers are therefore $q_j(1+o(d^{-2}))>B_j$. Each stage uses $O(\log L)=O(\log d+\Lambda)$ vertices. For bounded $d+h$, apply the result already proved with one sufficiently large fixed value in place of all $B_j$, preserving an absolute implied constant. The calculation following \eqref{matrix} proves the structural claims, and Sections~2 and~\ref{sep} give the lower bounds.
\end{proof}

\newpage
\section{The perfect matching version}\label{pm}

\begin{theorem}
The conclusions of Theorems~\ref{signs} and~\ref{univ} also hold with the two requirements on the maximum independent set and $2\al-|V|$ replaced by the requirement of a perfect matching. In Theorem~\ref{univ} normalize the polynomial by its constant term, using $P_T(x/L^2)/P_T(0)$. In particular the minimum order for $k$ consecutive terminal failures with the prescribed margins among subcubic trees with a perfect matching is $\Theta(d\log d+d\Lambda)$.
\end{theorem}

\begin{proof}
The tree $G_N$ has a matching covering all vertices except its root. Indeed each extension matches the old root to the first new vertex, and the extra path, if present, has its own perfect matching. Thus $D$ has a perfect matching, and so does $W$ if $Q$ is perfectly matched.

We first need a larger auxiliary tree. Start with one vertex and perform \eqref{two} exactly $s=\lceil 4\log_2 L\rceil$ times. Call the result $G^*$, its parameter $N^*=3\cdot 2^s-2$ and its polynomials $a^*,b^*$. Write $u=x/L^2$ and $\delta=R/L^2$ on $|x|\le R$ for fixed $R>0$. Uniformly there,
\begin{equation}\label{large}
 \frac{b^*}{N^*}=1+O_R(s\delta),\qquad
 \frac{a^*}{N^*}=u+O_R(2^{-s}+s\delta^2).
\end{equation}
Indeed let $a_i,b_i$ be the intermediate polynomials and $N_i=3\cdot 2^i-2$. At $u=\delta\le1$, the quantity $2a_i+b_i$ grows by a factor at most $2+10\delta$ per step by \eqref{two}, and at zero grows by exactly two. Positivity therefore gives
\[
 |b_i(u)-N_i|\le3\cdot 2^i\big((1+5\delta)^i-1\big)
 =O_R(i\delta 2^i).
\]
Unrolling the first coordinate gives
\[
 a_s=(1+u)^s+u\sum_{i=0}^{s-1}(1+u)^{s-i} b_i .
\]
Use $(1+u)^{s-i}=1+O_R(s\delta)$ and $\sum_{i<s} N_i=N^*-1-2s$ to get \eqref{large}. In the last estimate $s\delta=O_R(1)$.

Modify each step \eqref{matrix} by adding a vertex $H$ whose children are $D$ and a new copy of $G^*$. Insert a new vertex $Y$ between $H$ and the new root, so the root has children $Y,W$. This preserves the degree bound. Match the new root with $Y$ and $H$ with the root of $G^*$, and use the matchings in $D,W$ and the remaining part of $G^*$. Hence every step preserves a perfect matching, starting with the empty tree.

\newpage
To compute the new step, divide the pair of $H$ by $z^{|H|/2} N^*$, where $|H|$ denotes the order of its rooted subtree. By \eqref{rec} the resulting pair is
\[
 J=t\frac{b^*}{N^*},\qquad
 K=(t+b)\frac{a^*+u b^*}{N^*}.
\]
The first entry represents root inclusion. Here $t=a+ub$ and $a,b$ are from the ordinary $G_N$ used twice in the step. In the next calculation divide the pair of each perfectly matched $Q$ by $z^{|Q|/2}$ and by the product of the factors $N^*$ introduced up to that point. Denote the resulting pair by $U,V$. The recurrence at $Y$ and then at the new root gives
\begin{equation}\label{perfect}
 \begin{pmatrix} U'\\V'\end{pmatrix}
 =
 \begin{pmatrix}
  (J+K)t & (J+K)t\\
  [K+u(J+K)]t & [K+u(J+K)](t+b)
 \end{pmatrix}
 \begin{pmatrix} U\\V\end{pmatrix}.
\end{equation}
Indeed the two entries at $Y$, with the same normalization as at $H$, are $zK$ and $J+K$. Moving from the sum of the orders of $H$ and $W$ to the order of $Q'$ introduces two vertices, accounting for the factor $z^{-1}$.

Now take $N=\max(1,\lfloor L\sqrt{b_*/2}\rfloor)$ at each step with target $b_*>0$. Equations~\eqref{large} and Lemma~\ref{tune} give
\[
 J=1+O_R((\log L)/L),\qquad
 K=(t+b)\big(2u+O_R((\log L)/L^4)\big)=O_R(1/L),
\]
uniformly for bounded $b_*$. In particular the bottom right entry of \eqref{perfect} is
\[
 2u(t+b)^2+O_R(1/L)=b_*x+O_R((\log L)/L).
\]
The other three entries have the approximations of \eqref{error}. The added order per step is $O(\log L)$.

For the growing range $0<b_*\le h^2$ in the proof of Theorem~\ref{signs}, on $|x|\le1$ the same estimates for $t$ and $(t+b)/L$ used there hold with $\sqrt{b_*/2}$ replacing $\sqrt{b_*}$. Thus $J=1+O(h\log L/L)$, $K=O(h/L)$, and the bottom right entry is
\[
 2u(t+b)^2+O(h^2\log L/L^2+h/L)=b_*x+O(h^3\log L/L).
\]
The other entries differ from their ideal values by $O(h\log L/L)$. Consequently the same bound $\epsilon$ applies with an enlarged absolute constant.

A perfectly matched tree has independence number half its order, by the matching upper bound and bipartiteness. Thus the sum of the two output entries is the desired reversed polynomial divided by the product of factors $N^*$. The fixed-length product argument still gives convergence to $p$, so its constant term tends to one and dividing by that term preserves the rate. For the growing-length product the same estimates on the unit disk give the same margins, since a common positive divisor cannot affect the ratios. The lower bounds of Sections~2 and~\ref{sep} apply unchanged.
\end{proof}

\newpage
\section{Limits and tilted coefficients}

\paragraph{Intermediate values of $2\al-|V|$.}
For any $0\le r\le d$ first use $d-r$ steps of \eqref{perfect}, then $r$ steps of \eqref{matrix}. Retain the common scalar normalization of the two entries at the switch. Each subsequent step increases $2\al-|V|$ by one, since the constant term of the sum stays positive. The error estimates are uniform over the two types of steps. Thus the approximation after division by $P_T(0)$ and the sign realization with the same margins and order bound hold with $2\al-|V|=r$.

\begin{corollary}
The locally uniform limits of polynomials $P_T(\rho x)$, for subcubic trees $T$ with a unique maximum independent set and positive scalars $\rho$ tending to zero, are precisely the entire functions with nonnegative Taylor coefficients and constant term one.
\end{corollary}
\begin{proof}
Necessity follows by convergence of each coefficient under locally uniform convergence. Conversely truncate the target Taylor series to approximate it within $1/(3j)$ on $|x|\le j$. Add sufficiently small positive amounts to any missing coefficients of positive degree, enlarging the degree to at least one if needed, at a further cost of at most $1/(3j)$. Use Theorem~\ref{univ} to approximate this polynomial to within $1/(3j)$ on the same disk with $L\ge j$. The resulting sequence has the desired limit.
\end{proof}

\begin{corollary}
For any $k\ge1$ there are subcubic trees for which the independence coefficients after a common tilt $a_i\mapsto \lambda^i a_i$ have at least $k$ strict interior local maxima. The activity $\lambda$ can be arbitrarily large.
\end{corollary}
\begin{proof}
Use Theorem~\ref{univ} with $d=2k$ and $p_j=2$ for odd $j$, $p_j=1$ for even $j$. At $\lambda=L^2$ the reversed tilted sequence divided by $\lambda^\al$ has first $2k+1$ entries converging to this alternating pattern.
\end{proof}

Levit~\cite{levit} proves unimodality under all downward tilts $0<\lambda\le1$ for sufficiently large forests. Here the tilt is upward and grows with the tree.

\paragraph{Provenance.}
OpenAI Codex generated the construction, proof and exposition. The argument does not rely on numerical experiments.

\end{document}